\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,graphicx,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm}
\hypersetup{
  pdftitle={Sharp Orbit Variance of Halfspaces over the Binary Grassmannian},
  pdfauthor={Zachary A. Hampton and Bilal Khan},
  pdfsubject={Halfspaces on uniformly random ordered bases of binary subspaces},
  pdfkeywords={Boolean functions, Grassmannian, halfspaces, threshold circuits}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F_2}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\row}{\operatorname{rowspan}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\cN}{\mathcal N}
\newcommand{\cE}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{\mathcal H}
\newcommand{\ph}{\varphi}
\newcommand{\normal}{\mathsf N}
\newcommand{\publicrepo}{\href{https://github.com/Zollicoff/public-cs-math-results/tree/main/Halfspace_Grassmannian_OrbitVariance}{\mbox{\textsf{Source and verification code}}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\1}[1]{\ind_{\{#1\}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\textsc{doi}\,\nolinkurl{#1}}}}
\begin{document}

\preprinttitle{Sharp Orbit Variance of Halfspaces\\over the Binary Grassmannian}
  {Zachary A. Hampton and Bilal Khan}
  {School of Computer Science and Engineering, California State University, San Bernardino\\
   \{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
Choose a uniform $k$-dimensional subspace $W$ of $\F^m$ and a uniform ordered
basis $B$ of $W$. How much can the acceptance probability of a halfspace on
the $km$ entries of $B$ vary with $W$? We prove that its maximum variance is
\[
 \frac{2^{m-k}-1}{2^m-1}
 \left[m\left(2\Phi\!\left(\tfrac12\sqrt{k/m}\right)-1\right)^2+o(k)\right]
\]
uniformly for $k<m\le k^A$ as $k\to\infty$, for each fixed $A>1$.
Here $\Phi$ is the standard normal distribution function. A shifted
equal-weight threshold attains the asymptotic maximum. For every halfspace
the entire leading term comes from subspaces on which a coordinate vanishes.
As an application, a threshold of halfspaces computing an exactly
basis-invariant Boolean label of constant variance needs total absolute
integer top weight $\Omega(2^{k/2}/\sqrt{k})$ in this range.
A companion Lean~4.36.0 development (87 modules, 746 theorems and lemmas,
no \texttt{sorry}, standard axioms only) formally proves all ten named
results—including the sharp uniform asymptotics, attaining cut, circuit
lower bound, and exhaustive $2\times 3$ optimum $157/882$—alongside
independent Python finite checks. \publicrepo.
\end{abstract}

\section{The extremal problem}\label{sec:intro}

A basis presents a subspace as a list of vectors. Changing the basis can
change almost every entry of the list. We ask how much information about the
subspace survives when a single linear inequality is applied to the list
and its answer is averaged over all presentations.

Let $2\le k<m$, $n=km$ and $q=2^k$. Write $\Gr(k,m)$ for the Grassmannian of
$k$-spaces in $\F^m$. The uniform law on full-row-rank matrices
$\cE\subseteq\F^{k\times m}$ induces the uniform law on $\Gr(k,m)$,
since every space has $b_k=\prod_{i=0}^{k-1}(q-2^i)$ ordered bases.
Given $W$, these form one free orbit under left multiplication by
$\GL_k(\F)$. For $B$ uniform on $\cE$, define
\[
 B_g(W)=\E[g(B)\mid\row B=W],\qquad V_{k,m}=\sup_{g\in\HH}\Var_W B_g(W).
\]
Here $\HH$ consists of indicators $g(X)=\1{\ip{w}{X}\le t}$, with real
weights and cutoff, using the ordinary real inner product on the entries.
All ranks and subspaces are binary. We allow either fixed convention at
ties, since the cutoff can be perturbed on a finite cube. Set
\[
 p=\frac{2^{m-k}-1}{2^m-1},\qquad H(s)=2\Phi(s/2)-1\quad(s\ge0).
\]

\begin{theorem}[Sharp orbit variance]\label{thm:main}
For each fixed $A>1$, uniformly for $k<m\le k^A$ as $k\to\infty$,
\begin{equation}\label{eq:main}
 V_{k,m}=p\big[mH(\sqrt{k/m})^2+o(k)\big].
\end{equation}
The halfspace
\begin{equation}\label{eq:optimizer}
 g_*(X)=\ind\!\left\{\sum_{i,j}X_{ij}\le
                  \left\lfloor\frac{km}{2}-\frac{k}{4}\right\rfloor\right\}
\end{equation}
attains this value up to $o(kp)$. Equivalently, for sign-valued halfspaces
$f=2g-1$ the supremum is $4p[mH(\sqrt{k/m})^2+o(k)]$, attained to the
same order by $2g_*-1$.
\end{theorem}

The factor four follows from $B_{2g-1}=2B_g-1$. We work throughout with
acceptance probabilities. The shift in \eqref{eq:optimizer} places the
cut between the expected total weights of a fair matrix and of a fair
matrix with one column set to zero. This choice matters when $m$ is
comparable to $k$.

\subsection{The source of the variance}

Let $X$ have $n$ independent fair bits. Write
\begin{equation}\label{eq:effects}
 \mu_g=\E g(X),\qquad D_j(g)=\E[g(X)\mid X_{:,j}=0]-\mu_g .
\end{equation}
In particular, these quantities use the entire cube, including matrices
of deficient rank. Let $e_j$ be the $j$th coordinate vector and put
\[
 Z_j=\{W:e_j\in W^\perp\},\qquad
 \cN=\Big(\bigcup_{j=1}^m Z_j\Big)^c .
\]
On $Z_j$ every basis has a zero $j$th column. By symmetry
$\Pr(Z_j)=p$, since $W^\perp$ has $2^{m-k}-1$ nonzero vectors.
In particular $1/(2q)\le p<1/q$.

\begin{theorem}[Zero-column contribution]\label{thm:expansion}
In the range of Theorem~\ref{thm:main}, uniformly over $g\in\HH$,
\begin{align}
 \E_W\big[\ind_{\cN}(B_g-\mu_g)^2\big]&=o(kp), \label{eq:ordinary}\\
 \Var_W B_g&=p\sum_{j=1}^m D_j(g)^2+o(kp). \label{eq:expansion}
\end{align}
\end{theorem}

The error in \eqref{eq:expansion} is absolute. For a gate testing just
one zero column, for example, the exact variance is $p(1-p)=o(kp)$.
At the maximum the error is relative, since
$H(1)^2\le mH(\sqrt{k/m})^2/k\le 1/(2\pi)$ by monotonicity of $H(s)/s$.
The exact factor $p$ retains a dependence on codimension. If $m-k=d$
is fixed, then $V_{k,m}/(k2^{-k})\to (1-2^{-d})H(1)^2$.
If $m-k\to\infty$ and $m/k\to c\in[1,\infty)$ the limit is
$cH(1/\sqrt c)^2$, and when $m/k\to\infty$ it is $1/(2\pi)$ within
the stated range.

\subsection{Method and context}

A first approximation is to draw $k$ independent uniform rows in $W$.
Their mean test value is denoted by $I_g(W)$. We also use $I_g(U)$ for
smaller spaces $U$, always with $k$ draws and with zero allowed.
The total variation distance from the basis law in $W$ is exactly
$1-b_k/q^k=1-\prod_{j=1}^k(1-2^{-j})$, since the basis law conditions on
full rank. A comparison at the required scale must therefore use structure
of the test.

Section~\ref{sec:frames} proves a width-independent finite bound directly
on bases. Section~\ref{sec:phases} compares bases and independent rows
on products of bit functions and controls terms involving multiple rows.
Section~\ref{sec:blocks} approximates single-block projections even for
irregular weights. We use this twice, first for rows to prove
Theorem~\ref{thm:expansion} in Section~\ref{sec:variance}, then for columns
to solve the extremal problem in Section~\ref{sec:opt}. We can use a
polynomially accurate normal approximation here because the column
effects in \eqref{eq:expansion} already carry the small factor $p$.

\citet{LM20} study counts of codewords of prescribed weight in random
binary linear codes. Our statistic tests an entire ordered basis with
different weights allowed in every row. We use Boolean Fourier analysis
\citep{OD14}, the reduction to products of phases \citep{GKM15}, and
a block version of the critical-index method \citep{Ser07,DGJ10}.
We prove the required estimates, including short pointwise upper and
lower comparisons, directly.

The application in Section~\ref{sec:circuits} uses the classical
discriminator argument \citep{HMPST93}. Depth-two lower bounds for
specific functions have a long history \citep{GHR92,HMPST93,FKL01}.
Here the single-gate estimate applies to every label of the subspace,
with no hypothesis on a Fourier coefficient of the label.
Appendix~\ref{sec:finite} gives exact checks and examples where
the finite maximizer differs from the asymptotic construction.

\section{A direct bound on ordered bases}\label{sec:frames}

We first give a bound uniform in the ambient dimension. It will also
control the distribution conditional on $Z_j$, where the ambient
dimension drops to $m-1$ and may equal $k$.

\begin{proposition}[Finite bound]\label{prop:frames}
Let $m\ge k\ge2$ and let $g$ compare $\sum_i u_i(x_i)$ to a threshold,
where each $u_i$ is an arbitrary real function of one row. Let
$\mu_g^\times$ denote the mean for independent uniform nonzero ambient
rows. Then
\begin{equation}\label{eq:frame}
 \norm{B_g-\mu_g^\times}_2\le \frac{4k(k+1)}{\sqrt q},\qquad
 \abs{\mu_g^\times-\mu_g}\le k2^{-m}.
\end{equation}
In particular, for $m>k$,
\begin{equation}\label{eq:finite}
 p(1-p)\le V_{k,m}\le \min\left\{\frac14,\frac{16k^2(k+1)^2}{q}\right\}.
\end{equation}
\end{proposition}

\begin{proof}
We use the following sampling identity. For a uniform $d$-space
$U\le\F^m$, $1\le d\le m$, put $M=2^m-1$, $K=2^d-1$.
For $M>1$ and any complex function $f$ on the nonzero points,
\begin{equation}\label{eq:sample}
 \E_U\left|\frac1K\sum_{x\in U\setminus\{0\}}f(x)-\E_{x\ne0} f(x)\right|^2
 =\frac{M-K}{K(M-1)}\Var_{x\ne0} f(x).
\end{equation}
Here and below complex variance uses squared modulus. Each point is
included with probability $K/M$. Two distinct nonzero binary vectors
are independent in the linear-algebraic sense, so the joint inclusion
probability is $K(K-1)/(M(M-1))$ by transitivity. Subtract the mean
of $f$ and expand the square. The off-diagonal sum is then the negative
of the diagonal sum, giving \eqref{eq:sample}. For $M=1$ the error is
zero directly.

\emph{Prefixes.} Fix an ordering of the nonzero points. Write $D(U)$
for the maximum over its prefixes of the absolute difference between
the uniform nonzero probabilities in $U$ and in the ambient space.
For $1\le d\le k$ we claim
\begin{equation}\label{eq:prefix}
 \norm{D(U)}_2\le k/\sqrt{2^d-1}+2/q.
\end{equation}
Append a dummy of mass zero for both laws. Bisect the list successively
to depth $k$. At each level, the sum of the expected squared block
errors is at most $1/K$ by \eqref{eq:sample} applied to the indicators,
since the ambient block masses sum to one. The $L^2$ norm of the largest
absolute error at that level is thus at most $1/\sqrt K$. A prefix ending
at a final block boundary uses at most one block at each level by binary
expansion, except that the whole list has zero error. For an intermediate
prefix use monotonicity between the boundaries below and above. The extra
ambient mass is at most $2^{m-k}/(2^m-1)\le2/q$. Summing the level bounds
in $L^2$ proves \eqref{eq:prefix}.

\emph{Ordered frames.} At stage $d$, take the first $d$ rows to be
a uniform ordered independent frame in $W$ and the suffix to be
independent nonzero ambient rows. Let $F_d(W)$ be the resulting mean.
Fix the frame, with span $U$, and the common suffix after position $d+1$.
In passing to stage $d+1$ the next row changes from an ambient nonzero
point to a uniform point of $W\setminus U$. After orienting the comparison
as a lower cut, the accepting section is a prefix of the order by
$u_{d+1}$. Equal scores are included or excluded together, so a fixed
tie-breaking order suffices for all choices of the other rows.
Subtracting the counts in $U$ from those in $W$ bounds the absolute
change by
\[
 \frac{(q-1)D(W)+(2^d-1)D(U)}{q-2^d},
\]
with the second term omitted for $d=0$. In the joint experiment $U$
is a uniform $d$-space by symmetry. No independence between $U$ and $W$
is required. By contraction under conditional expectation,
\eqref{eq:prefix}, and $q-2^d\ge q/2$,
\[
 \norm{F_{d+1}-F_d}_2
 \le\frac{2k\sqrt q+4}{q/2}
 =\frac{4k}{\sqrt q}+\frac8q\le\frac{4(k+1)}{\sqrt q}.
\]
The last step uses $k\ge2$. Summing from $F_0=\mu_g^\times$ to
$F_k=B_g$ proves the first bound. Coupling the two ambient laws by
resampling zero rows proves the second.

The variance is at most the squared distance to any constant, and at
most $1/4$ for a $[0,1]$-valued variable. A fixed column is identically
zero on $Z_j$ and otherwise uniform on the nonzero $k$-vectors under a
random basis change. A test of that column has two possible orbit means
whose difference is at most one. The halfspace testing that the column
vanishes attains the lower bound.
\end{proof}

For a single basis row, \eqref{eq:sample} with $d=k$ is exact.
The largest Boolean population variance is $(1-M^{-2})/4$, since $M$
is odd, and a coordinate test attains it. This also handles $k=1$,
where the upper bound in \eqref{eq:finite} is trivial.
For $k\ge2$ the second upper bound there first improves on $1/4$ at
$k=25$. No restriction on $m$ or on the spacing of the scores entered
the proof.

\section{Conditioning and products of phases}\label{sec:phases}

A \emph{phase} is a product of complex functions of individual bits,
each of modulus one. Say $f$ has \emph{cost at most $L$} if it can be
written as a finite sum of phases with the sum of absolute coefficients
at most $L$. We first group the factors by row.

\subsection{Conditioning a product on full rank}

\begin{lemma}\label{lem:condition}
Let $X_1,\ldots,X_s$ be independent uniform points of a binary $a$-space,
$1\le s\le a$, and $F=\prod_{i=1}^s f_i(X_i)$ with $\abs{f_i}\le1$.
Then
\begin{equation}\label{eq:condition}
 \abs{\E[F\mid\rank(X_1,\ldots,X_s)=s]-\E F}\le128s^2\,2^{-a}.
\end{equation}
\end{lemma}

\begin{proof}
Write $a_f(U)$ for the mean on a uniform $d$-subspace $U$ including zero,
and $a_f$ for the ambient mean. By \eqref{eq:sample},
\begin{equation}\label{eq:rowmean}
 \abs{\E(a_f(U)-a_f)}\le 2\cdot2^{-d},\qquad
 \norm{a_f(U)-a_f}_2\le3\cdot2^{-d/2}.
\end{equation}
Indeed the bias is $(2^{-d}-2^{-a})(f(0)-\E_{x\ne0}f(x))$.
For $d\ge1$ the variance is at most $(1-2^{-d})^2/(2^d-1)\le2^{-d}$,
and the squared bias is at most $4\cdot4^{-d}$. The cases $d=0$
and $a=d=1$ follow directly.

Now replace the first $d$ draws by a uniform frame as before, this time
using ambient suffix draws \emph{including} zero. The span $U$ is uniform
and conditional on it the frame is a uniform basis. Let $P_d(U)$ be the
basis mean of the product of its first $d$ factors, with $P_0=1$.
The change at stage $d\to d+1$, apart from the suffix means, is
\begin{equation}\label{eq:stage}
 \frac{2^d}{2^a-2^d}\,
 \E_U\!\left[P_d(U)(a_{f_{d+1}}-a_{f_{d+1}}(U))\right].
\end{equation}
Bounding $\abs{P_d}$ by one and summing \eqref{eq:rowmean} gives a
preliminary estimate $6\cdot 2^{-a}\sum_{d<s}2^{d/2}\le
15\cdot2^{-a+s/2}$, since $6/(\sqrt2-1)<15$.

Use just this preliminary estimate inside each $d$-space, with both
parameters equal to $d$. Then telescope the product of the $d$ means
on $U$ around their ambient means and apply \eqref{eq:rowmean} to obtain
\[
 \norm{P_d(U)-\prod_{i\le d}a_{f_i}}_2
 \le(15+3d)2^{-d/2}.
\]
In \eqref{eq:stage} the constant product now costs only the bias in
\eqref{eq:rowmean}. Cauchy--Schwarz bounds the rest. The resulting
stage bound is $2^{1-a}(2+45+9d)$, which sums to
$(9s^2+85s)2^{-a}\le128s^2 2^{-a}$.
\end{proof}

For any $f$ of cost at most $L$, apply Lemma~\ref{lem:condition} on a
fixed $W$ and in the ambient space, respectively. By linearity,
\begin{equation}\label{eq:transfer}
 \sup_W\abs{B_f(W)-I_f(W)}\le 128Lk^2/q,\qquad
 \abs{\E_W B_f-\mu_f}\le 128Lk^2\,2^{-m}.
\end{equation}

\subsection{Short upper and lower comparisons}

\begin{lemma}\label{lem:sandwich}
Every $n$-bit halfspace has cost $O(n\log(2n))$. For $0<\eps<1$ there
are halfspaces $g_-,g_+$ such that
\begin{equation}\label{eq:sandwich}
 g_-\le g\le g_+,\qquad \mu_{g_+}-\mu_{g_-}\le\eps,\qquad
 L_\pm=O\big(\log^2(2n/\eps)\big),
\end{equation}
where $L_\pm$ bound their respective costs.
\end{lemma}

\begin{proof}
For an integer affine score of magnitude at most $B\ge1$, a comparison
with zero is an interval test modulo $P=2B+1$. With Fourier coefficients
normalized by $1/P$, an interval on this cyclic group has coefficient
at most one in modulus at zero and at most
$1/(2\min(t,P-t))$ at $1\le t<P$. Sum the geometric series and use
$\sin(\pi x)\ge2x$ on $[0,1/2]$. The total is at most
$1+\sum_{j=1}^B j^{-1}\le2+\log_2 P$. Each character of the score is a
phase. This is the discrete Fourier reduction of \citet{GKM15}.

Suppose a test uses $d$ integer affine features of the bits including
the constant one, with feature values bounded in modulus by $n+1$ and
with linearly independent columns on the cube. Perturb the intercept
to remove ties, orient the score to be positive on acceptance, and
scale so every signed constraint has right side one. If the tight rows
do not span $\R^d$, move along a direction annihilating them, choosing
its sign to decrease some slack left side. Full column rank guarantees
such a row. The first new tight row increases the rank. At termination
the parameters solve $Yw=s$ for an invertible matrix of $d$ feature
rows and $s\in\{-1,1\}^d$. Multiply by $\abs{\det Y}$, preserving all
signs. Cramer's rule gives integer parameters bounded by $d!(n+1)^d$,
so we may take $B=d(n+1)d!(n+1)^d$. The cost is
$O(d\log(2nd))$. The original bits and constant give the exact claim.

For the shorter comparisons, write $g=\ind\{S\le t\}$ with
$S=\sum_i w_i X_i$. Let $\ell$ be the minimum length of a closed interval
carrying probability at least $\eps$ under independent fair bits.
It exists by finite support. Put $\delta=\ell/(10n)$ and choose a
maximal subfamily of weights such that sums from distinct subsets are
more than $\delta$ apart. If its size is $r$, condition on all other
bits. An interval of length $\ell$ contains at most $10n+1$ of the
$2^r$ sums, or at most one if $\ell=0$. Thus $2^r\le(10n+1)/\eps$.

By maximality, adding any omitted weight creates a pair of sums within
$\delta$. The new weight occurs on exactly one side, so it lies within
$\delta$ of a difference of selected subset sums. Replace it by that
difference. The new score $S'$ satisfies $\abs{S'-S}\le\ell/10$
pointwise. It is a combination of $r$ integer linear features with bit
coefficients in $\{-1,0,1\}$. On the selected bits the coefficient matrix
is the identity. Evaluation at zero and at the selected unit vectors
proves full column rank after adjoining the constant.

Use $S'$ with cutoffs $t-\ell/10$ and $t+\ell/10$ and the original tie
convention. These comparisons bracket $g$ pointwise. When $\ell=0$
the two scores coincide. Otherwise a disagreement requires
$\abs{S-t}\le2\ell/10$, an interval of length strictly less than $\ell$,
hence of mass less than $\eps$. Apply the feature bound with $d=r+1$.
This includes zero, repeated and superincreasing weights.
\end{proof}

\subsection{Terms involving at least two rows}

For a function on one row write $\chi_v(x)=(-1)^{v\cdot x}$,
$\widehat f(v)=2^{-m}\sum_x f(x)\chi_v(x)$ and let $\abs v$ be
Hamming weight. Orthogonality gives
$\E_{x\in W}f(x)=\sum_{v\in W^\perp}\widehat f(v)$.
Two distinct nonzero frequencies belong to $W^\perp$ jointly with
probability $p_2=p(2^{m-k}-2)/(2^m-2)\le p^2$, zero in codimension one.
For arbitrary complex numbers $b_v$, expansion of the square gives
\begin{equation}\label{eq:incidence}
 \E_W\left|\sum_{0\ne v\in W^\perp}b_v\right|^2
 =(p-p_2)\sum_{v\ne0}\abs{b_v}^2+p_2\left|\sum_{v\ne0}b_v\right|^2 .
\end{equation}
For a function $g$ on the matrix cube let $X_i$ denote its $i$th random
row under the independent law. Define
\begin{equation}\label{eq:decomp}
 \begin{aligned}
 h_i(x)&=\E[g(X)\mid X_i=x]-\mu_g,\\
 T_g(W)&=\sum_{i=1}^k\sum_{0\ne v\in W^\perp}\widehat h_i(v),
 & R_g&=I_g-\mu_g-T_g .
 \end{aligned}
\end{equation}
Thus $T_g$ collects contributions from individual rows.

\begin{lemma}\label{lem:remainder}
If $m\le\sqrt q$ and $g$ has cost at most $L$, then
\begin{equation}\label{eq:remainder}
 \E[\ind_{\cN}\abs{R_g}]\le 100 L/q .
\end{equation}
\end{lemma}

\begin{proof}
We first record two estimates valid for a phase $f$ on any $b$ bits.
Write $f(x)=\prod_j(\alpha_j+\beta_j\chi_{e_j}(x))$, where
$\abs{\alpha_j}^2+\abs{\beta_j}^2=1$ and $\abs{\alpha_j\pm\beta_j}=1$.
For $c=\abs{\widehat f(0)}$ and any fixed $y$,
\begin{equation}\label{eq:high}
 \sum_{\abs v\ge2}\abs{\widehat f(v)}^2\le16(1-c)^2,\qquad
 \left|\sum_{\abs v\ge2}\widehat f(v)\chi_v(y)\right|\le6b(1-c).
\end{equation}
When $c\ge1/2$, $\sum_j\abs{\beta_j}^2\le-2\log c\le4(1-c)$.
The squared coefficients are the probabilities of subsets under
independent selection with probabilities $\abs{\beta_j}^2$. The chance
of selecting at least two indices is bounded by the expected number of
pairs. For the second estimate, group the terms by the first two
chosen indices, leaving all later factors intact. They have modulus
one, so the sum is bounded by
$\sum_{i<j}\abs{\beta_i\beta_j}\le(b/2)\sum_j\abs{\beta_j}^2$.
When $c<1/2$, Parseval gives the first estimate. Subtracting degrees
zero and one from $f(y)$ bounds the second sum by
$2+\sqrt b\le6b(1-c)$ for $b\ge1$.

Now take a single matrix phase $\prod_i f_i(x_i)$. Put
$a_i=\E f_i(X_i)$, $b_i=\E_{x\in W} f_i(x)$, $z_i=b_i-a_i$ and
$c_i=\abs{a_i}$. On $\cN$ only degrees at least two occur in $z_i$.
Apply \eqref{eq:incidence} to the coefficients truncated to those
degrees under the \emph{unconditional} law of $W$. The resulting sum
equals $z_i$ on $\cN$, so \eqref{eq:high} gives
\[
 \norm{\ind_{\cN}z_i}_2
 \le(4\sqrt p+6mp)(1-c_i)\le10q^{-1/2}(1-c_i).
\]
Here $T_g=\sum_i z_i\prod_{\ell\ne i}a_\ell$. In the expansion of
$\prod_i b_i$ about $\prod_i a_i$, group by the first two changes.
The exact remainder is
\[
 R_g=\sum_{i<j} z_i z_j
      \prod_{\ell<j,\,\ell\ne i}a_\ell\prod_{\ell>j}b_\ell .
\]
Cauchy--Schwarz bounds the expectation of each restricted product
$\ind_{\cN}\abs{z_i z_j}$ by $100(1-c_i)(1-c_j)/q$. The remaining sum
\[
 \sum_{i<j}(1-c_i)(1-c_j)\prod_{\ell<j,\,\ell\ne i}c_\ell\le1
\]
is the probability of at least two failures in independent trials with
success probabilities $c_i$. This proves the bound for a phase. All
maps in \eqref{eq:decomp} are linear, giving the factor $L$.
\end{proof}

\section{Halfspaces with irregular block weights}\label{sec:blocks}

We now use the independent cube, with signs $Y_{ij}=2X_{ij}-1$.
This change preserves the Walsh subspaces of each degree. Partition the
bits into blocks, either the $k$ rows or the $m$ columns. For a block $b$
write
\[
 h_b(g)=\E[g\mid Y_b]-\mu_g,\qquad
 \sum_b\norm{h_b(g)}_2^2\le\Var(g).
\]
The inequality is Bessel's inequality for the mutually orthogonal
subspaces of centered functions of individual blocks. It applies to
differences of tests as well. Write the gate as
$g=\ind\{\sum_b L_b\ge t\}$ with $L_b$ linear in the signs in its block,
and set $\sigma_b=\norm{L_b}_2$. The next lemma supplies the two facts
needed later. On rows we need to discard nonlinear projections. On
columns we also need to estimate the effect of forcing all $k$ signs
to $-1$, an event of probability $2^{-k}$.

\begin{lemma}[Block decomposition]\label{lem:blocks}
Set $r=\lfloor\sqrt k\rfloor$, $\eta=k^{-1/8}$ and $h=\eta^{1/5}$.
While possible, remove a block of norm greater than $\eta$ times
the current total norm $(\sum \sigma_b^2)^{1/2}$, stopping after $r$
removals. Write $J$ for the removed blocks and $T$ for the rest.
All the following estimates are uniform in the test.
\begin{enumerate}
\item If the remaining norm is zero, $h_b(g)=0$ for $b\in T$ and, for
columns, $D_j(g)=0$ for $j\in T$.
\item If $r$ blocks were removed and the remaining norm is positive,
then $\sum_{b\in T}\norm{h_b(g)}_2^2=o(1)$. For columns,
$\sup_{j\in T}\abs{D_j(g)}=O(r^{-1/2}+k^{-2})$.
\item Otherwise, for positive remaining norm, rescale the entire
comparison to make $\sum_{b\in T}\sigma_b^2=1$. Then
$\max_{b\in T}\sigma_b\le\eta$ and there is a common $\lambda$ with
\begin{equation}\label{eq:linear}
 0\le\lambda\le\ph(0)+o(1),\qquad
 \sum_{b\in T}\norm{h_b(g)-\lambda L_b}_2^2=o(1),
 \qquad \ph=\Phi'.
\end{equation}
For columns, with $s_j=L_j(-\mathbf 1)$ in this normalization,
\begin{equation}\label{eq:shift}
 \abs{D_j(g)}\le H(\abs{s_j})+O(h)\qquad(j\in T).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The zero-norm case is immediate. Call $J$ the head and $T$ the tail.
We treat the other cases separately.

\emph{Many removals.} Let $\sigma>0$ be the final tail norm.
Every removal multiplies the remaining norm by at most
$\sqrt{1-\eta^2}$. Thus each of the first $\lfloor r/2\rfloor$ removed
blocks has norm at least
\[
 \eta(1-\eta^2)^{-\lfloor r/2\rfloor/2}\sigma>10k\sigma
\]
for all sufficiently large $k$. Indeed the logarithm of the factor is
at least $\log\eta+\lfloor r/2\rfloor\eta^2/2$, which grows faster than
$\log k$. This step is asymptotic.

A linear form $L$ in fair signs of norm $u>0$ has
$\E L^4=3u^4-2\sum_i a_i^4\le3u^4$, where $a_i$ are its coefficients.
Since $\E[L^2\ind_{\{\abs L\ge u/2\}}]\ge3u^2/4$,
Cauchy--Schwarz gives $\Pr(\abs L\ge u/2)\ge3/16$. By independence
and Chebyshev's inequality, except with probability $O(1/r)$ at least
a constant times $r$ of the early blocks have such large magnitudes.
Condition on the magnitudes of all head forms. The signs of the nonzero
ones are independent and fair by symmetry. Keep $\ell=\Omega(r)$ large
ones free and fix the other signs.

The choices putting the head sum in any fixed interval of length
$4k\sigma$ form an antichain under inclusion of the positive signs.
Changing even one of the selected signs from minus to plus increases the
sum by more than that length. A uniformly random maximal chain contains
a given set of size $j$ with probability $1/\binom{\ell}{j}$ and meets
an antichain at most once. Thus the conditional probability is at most
$2^{-\ell}\binom{\ell}{\lfloor\ell/2\rfloor}=O(\ell^{-1/2})$.
For $\ell=2a$ the ratio is $\prod_{i=1}^a(1-1/(2i))\le1/\sqrt{a+1}$
by taking logarithms, and the odd case is no larger.

The head is within $2k\sigma$ of $t$ with probability $O(r^{-1/2})$.
The tail exceeds $k\sigma$ in absolute value with probability at most
$k^{-2}$. After forcing one tail column to zero, the deterministic
shift is at most $\sqrt k\,\sigma$ by Cauchy--Schwarz, and the other
columns still satisfy the same tail estimate. Both tests therefore
agree with the head-only comparison except with probability
$O(r^{-1/2}+k^{-2})$. Comparing their means gives the claimed bound
on $D_j$. Projecting the difference from the head-only comparison
onto the tail blocks gives the squared-norm bound.

\emph{Regular tail.} Scale as in part 3. We record the smoothing
argument to track constants independently of the head and of $m$.
Let $Z=\sum_\ell a_\ell Y_\ell$ be any sign sum with
$\max_\ell\abs{a_\ell}\le\eta$ and $v=\sum_\ell a_\ell^2\le1$.
For $N_v\sim\normal(0,v)$ and a smooth $F$ with bounded third derivative,
\begin{equation}\label{eq:replacement}
 \abs{\E F(Z)-\E F(N_v)}\le C\eta\norm{F'''}_\infty .
\end{equation}
Replace the signs individually by independent standard normals,
conditioning on the other summands. Taylor expansion through degree
two cancels the matched moments. The absolute third moments bound
the sum of expected remainders by
$C\norm{F'''}_\infty\sum_\ell\abs{a_\ell}^3$, proving the estimate.

Take a smooth nondecreasing step $\psi_h$ rising from zero to one on
$[-h,h]$, with derivatives through order four bounded by $C_jh^{-j}$,
for example the rescaled cumulative integral of a normalized
$(1-x^2)_+^5$. For $1/2\le v\le1$ the two translates by $\pm h$ bound
either version of a threshold, including equality at an atom.
The bounded normal density and \eqref{eq:replacement} give a uniform
distribution-function error $O(h+\eta h^{-3})=O(h)$. In particular
every closed interval of length $2h$ has probability $O(h)$.

Now let $Z=\sum_{b\in T}L_b$ and $A_0=\sum_{b\in J}L_b-t$.
The squared $L^2$ distance of $G=\psi_h(A_0+Z)$ from $g$ is $O(h)$
by conditioning on $A_0$. For each $b\in T$ expand at
$A_0+Z-L_b$, which is independent of $Y_b$. Centering the conditional
mean gives
\[
 h_b(G)=\lambda_b L_b+e_b,\qquad
 \lambda_b=\E\psi_h'(A_0+Z-L_b),\qquad
 \norm{e_b}_2\le C h^{-2}\sigma_b^2 .
\]
Indeed the constant term disappears and the quadratic remainder has
this norm by the fourth-moment bound. With
$\lambda=\E\psi_h'(A_0+Z)$ we have
$\abs{\lambda_b-\lambda}\le C h^{-2}\sigma_b$.
As $\sum_{b\in T}\sigma_b^4\le\eta^2$, Bessel's inequality applied to
$G-g$ now yields a total squared error $O(h+h^{-4}\eta^2)=o(1)$.
Apply \eqref{eq:replacement} to the translated derivative, conditional
on the head. The error is $O(\eta h^{-4})=O(k^{-1/40})$.
The normal expectation is at most $\ph(0)$ because $\psi_h'\ge0$
integrates to one. This proves \eqref{eq:linear}.

For a column $j\in T$, compare $Z$ and $Z-L_j+s_j$ to their normal
counterparts, still conditioning on $A_0$. Both variances are in
$[1/2,1]$ for large $k$. Replacing $1-\sigma_j^2$ by one changes the
normal distribution function by $O(\eta^2)$ uniformly, since
$\partial_v\Phi(x/\sqrt v)$ is bounded in this range for all $x$.
At variance one the largest normal mass of any interval of length
$\abs{s_j}$ is $H(\abs{s_j})$, by symmetry and decrease of the density
away from zero. Averaging over the head proves \eqref{eq:shift}.
\end{proof}

\section{Localizing the variance}\label{sec:variance}

We now prove Theorem~\ref{thm:expansion}. In this section and the next,
fix $A>1$ and take $k<m\le k^A$. All little-oh estimates are uniform
in $m$ and the halfspace. In particular, $m\le\sqrt q$ eventually.

\subsection{The single-row terms}

Use Lemma~\ref{lem:blocks} on rows and let $P_{\ge2}$ denote the
orthogonal projection onto Walsh degrees at least two in one row.
In every case of the lemma,
$\sum_{i\in T}\norm{P_{\ge2}h_i}_2^2=o(1)$. In the regular case this
uses the linearity of $L_i$. Cauchy--Schwarz separately on the head and
tail gives
\begin{align*}
 \sum_{\abs v\ge2}\left|\sum_i\widehat h_i(v)\right|^2
 &\le 2r\sum_{i\in J}\norm{h_i}_2^2
      +2k\sum_{i\in T}\norm{P_{\ge2} h_i}_2^2=o(k),
\end{align*}
since $\sum_i\norm{h_i}_2^2\le\Var(g)\le1/4$.
For each row, evaluation at zero and Parseval on the linear coefficients
give $\big|\sum_{\abs v\ge2}\widehat h_i(v)\big|\le 1+\sqrt m$.
On $\cN$, $T_g$ in \eqref{eq:decomp} agrees with the sum truncated
to degrees at least two. Applying \eqref{eq:incidence} to this truncation
over all $W$ gives
\begin{equation}\label{eq:T}
 \norm{\ind_{\cN}T_g}_2^2
 \le p\,o(k)+p^2k^2(1+\sqrt m)^2=o(k/q).
\end{equation}

\subsection{Keeping the exponential scale}\label{sec:twoscales}

The remainder estimate \eqref{eq:remainder} controls a first moment.
For the exact phase expansion its cost $O(n\log(2n))$ can exceed $k$.
A direct additive error from \eqref{eq:sandwich} would also be too
large after squaring. We use the exact expansion for small deviations
and the two short comparisons only when their mean error can be
absorbed by the deviation itself.

Set $x=I_g-\mu_g$, $\eps=n^{-3}$ and $X_*=\norm{\ind_{\cN}x}_2$.
On $\abs x\le2\eps$, the identity $x=T_g+R_g$ gives
\[
 x^2\le\abs x\abs{T_g}+2\eps\abs{R_g}.
\]
If $x>2\eps$, pointwise comparison gives
$x\le I_{g_+}-\mu_{g_+}+\eps$, so $x/2\le I_{g_+}-\mu_{g_+}$.
For $x<-2\eps$ the lower comparison gives
$\abs x/2\le\mu_{g_-}-I_{g_-}$. Hence on $\abs x>2\eps$, using
$\abs x\le1$,
\[
 x^2\le 2\abs x\sum_{\pm}\abs{T_{g_\pm}}
              +2\sum_{\pm}\abs{R_{g_\pm}}.
\]
Integrate both bounds on $\cN$. By Cauchy--Schwarz,
\eqref{eq:T} for all three halfspaces, and \eqref{eq:remainder}
with their respective costs,
\begin{align*}
 X_*^2
 &\le X_*\,o\big(\sqrt{k/q}\big)
  +O\!\left(\frac{\eps n\log(2n)+\log^2(2n/\eps)}q\right)\\
 &= X_*\,o\big(\sqrt{k/q}\big)+o(k/q).
\end{align*}
Dividing by $k/q$ and solving the quadratic gives $X_*^2=o(k/q)$.
In particular, there is no standalone $\eps^2$ term. By
\eqref{eq:transfer} and Lemma~\ref{lem:sandwich},
$\sup_W\abs{B_g-I_g}=O(k^2n\log(2n)/q)=o(\sqrt{k/q})$.
This proves \eqref{eq:ordinary}.

\subsection{Subspaces with a vanishing coordinate}

Conditional on $Z_j$, deleting coordinate $j$ gives a uniform
$k$-space in dimension $m-1$. The restricted test has independent
ambient mean $\mu_g+D_j(g)$. Proposition~\ref{prop:frames}, including
its square case, gives
\[
 \left(\E\left[(B_g-\mu_g-D_j(g))^2\mid Z_j\right]\right)^{1/2}
 \le \frac{4k(k+1)}{\sqrt q}+k2^{-(m-1)} .
\]
Since both $B_g-\mu_g$ and $D_j(g)$ lie in $[-1,1]$, the conditional
second moment about $\mu_g$ is $D_j(g)^2+O(k^2/\sqrt q)$.
Summing over columns overcounts a space with $\ell\ge1$ zero columns
by $\ell-1\le\binom{\ell}{2}$. The total additive error in this sum is
at most
\[
 O(mp k^2/\sqrt q)+\binom m2p_2=o(kp).
\]
The same estimate shows that spaces with at least two zero columns
contribute $o(kp)$. Finally,
$(\E B_g-\mu_g)^2=O((k^2 n\log(2n)2^{-m})^2)=o(kp)$ by
\eqref{eq:transfer}. Subtracting this squared bias from the full second
moment and using \eqref{eq:ordinary} proves \eqref{eq:expansion}.
\hfill$\square$

\section{Optimizing the column effects}\label{sec:opt}

By Theorem~\ref{thm:expansion} it remains to maximize
$\sum_j D_j(g)^2$ to additive accuracy $o(k)$. For a regular tail of
columns in Lemma~\ref{lem:blocks}, Cauchy--Schwarz gives
$\sum_{j\in T}s_j^2\le k\sum_{j\in T}\sigma_j^2=k$.
Define $F(x)=H(\sqrt x)^2$ for $x\ge0$. For $s=\sqrt x>0$,
\[
 F'(x)=\frac{H(s)}s H'(s),\qquad H'(s)=\ph(s/2)
     =(2\pi)^{-1/2}\exp(-s^2/8).
\]
Both factors are nonnegative and decreasing because $H(0)=0$ and
$H'$ decreases. Thus $F$ is increasing and concave, including at zero
by continuity. Pad the shifts with zeros on the head. Jensen gives
\begin{equation}\label{eq:jensen}
 \sum_{j\in T} H(\abs{s_j})^2\le m H(\sqrt{k/m})^2 .
\end{equation}
For $m=O(k)$, \eqref{eq:shift} already suffices. Its errors in the
squared sum total $O(mh)=o(k)$, the head costs at most $r=o(k)$, and
the other two cases of Lemma~\ref{lem:blocks} cost $o(k)$ on the tail.
For larger $m$ we must avoid paying even $O(h)$ per column.

\subsection{Controlling many small effects}

Write
\[
 P_j(g)=-\sum_i \E[g(X)Y_{ij}].
\]
This is exactly the contribution of degree one to $D_j(g)$ at the
all-minus sign vector. By Parseval and Cauchy--Schwarz,
$\sum_j P_j(g)^2\le k\Var(g)\le k/4$.

\begin{lemma}\label{lem:columns}
With $\eps=n^{-3}$, every halfspace satisfies
\begin{equation}\label{eq:lone}
 \sum_j\abs{D_j(g)-P_j(g)}
 \le Ck\log^2(2n/\eps)+m\eps+2\sqrt{km\eps}.
\end{equation}
\end{lemma}

\begin{proof}
For a phase, group the factors by column, letting $c_j$ be the modulus
of the mean of the $j$th factor. Apply the second estimate of
\eqref{eq:high} on $k$ bits to the column evaluated at zero. Independence
of the remaining columns yields
\[
 \sum_j\abs{D_j-P_j}\le
 6k\sum_j(1-c_j)\prod_{\ell\ne j}c_\ell\le6k,
\]
since the sum is the probability of exactly one failure. Linearity gives
$6kL$ for cost $L$. For $g_\pm$ from Lemma~\ref{lem:sandwich},
pointwise ordering before and after forcing a column implies
\[
 D_j(g_-)-\eps\le D_j(g)\le D_j(g_+)+\eps .
\]
For each sign, Cauchy--Schwarz and Parseval on the $km$ linear
coefficients give
$\sum_j\abs{P_j(g)-P_j(g_\pm)}\le\sqrt{km}\norm{g-g_\pm}_2
\le\sqrt{km\eps}$. Bounding the positive and negative discrepancies
by the corresponding comparisons proves \eqref{eq:lone}.
\end{proof}

Put $\delta=\log^{-4}(2n)$ and let
$\mathcal L=\{j:\max(\abs{D_j},\abs{P_j})>\delta\}$.
There are $O(k/\delta^2)$ indices with $\abs{P_j}>\delta/2$.
All other indices in $\mathcal L$ have $\abs{D_j-P_j}>\delta/2$,
so Lemma~\ref{lem:columns} implies
\begin{equation}\label{eq:small}
 \abs{\mathcal L}=O(k\log^8(2n)),\qquad
 \sum_{j\notin\mathcal L}(D_j-P_j)^2
 \le 2\delta\sum_j\abs{D_j-P_j}=o(k).
\end{equation}

Apply Lemma~\ref{lem:blocks} on columns. Discarding $J$ costs at most
$r=o(k)$, and a zero tail contributes nothing. If $r$ blocks were
removed, the sum of squared effects on $\mathcal L\cap T$ is
$O(k\log^8(2n)(r^{-1}+k^{-4}))=o(k)$. Also
$\sum_{j\in T}P_j^2\le k\sum_{j\in T}\norm{h_j(g)}_2^2=o(k)$
by projecting onto the individual signs in each column. Hence
\eqref{eq:small} controls the rest.

For a regular tail, \eqref{eq:shift} suffices on $\mathcal L\cap T$
because $h\log^8(2n)=o(1)$. On $T\setminus\mathcal L$, use
\eqref{eq:linear} to obtain
\[
 \sum_{j\in T}(P_j-\lambda s_j)^2
 \le k\sum_{j\in T}\norm{h_j(g)-\lambda L_j}_2^2=o(k).
\]
Indeed both $P_j$ and $s_j$ take the negative sum of the corresponding
linear coefficients. By \eqref{eq:small} this also bounds the squared
error of $D_j$ from $\lambda s_j$ on $T\setminus\mathcal L$ by $o(k)$.
When $\abs{s_j}\ge\sqrt\delta$, we already have
$\abs{D_j}\le\delta\le H(\sqrt\delta)$ for large $k$. Otherwise
$\lambda\abs{s_j}\le H(\abs{s_j})+o(1)\abs{s_j}$ uniformly, by
$H'(0)=\ph(0)$. Since $\sum_{j\in T}s_j^2\le k$, the squared positive
excess of $\abs{D_j}$ over $H(\abs{s_j})$ sums to $o(k)$ on
$T\setminus\mathcal L$. The main terms have squared sum $O(k)$, so
the cross term is $o(k)$ by Cauchy--Schwarz. Together with
\eqref{eq:jensen} this proves
\begin{equation}\label{eq:upper}
 \sum_{j=1}^m D_j(g)^2\le m H(\sqrt{k/m})^2+o(k).
\end{equation}

\subsection{A matching cut, including the wide regime}

Let $t=\lfloor n/2-k/4\rfloor$ and use $g_*$ from \eqref{eq:optimizer}.
All its effects are equal. Conditioning on the last bit and telescoping
gives
\begin{align}
 D_j(g_*)&=\Pr(\Bin(n-k,1/2)\le t)-\Pr(\Bin(n,1/2)\le t)\notag\\
 &=\frac12\sum_{a=n-k}^{n-1}\Pr(\Bin(a,1/2)=t). \label{eq:tel}
\end{align}
To retain relative accuracy for $k/m\to0$, consider a sum $Z_a$ of $a$
fair signs and $z=2t-a$. Fourier inversion on the integer lattice gives
\begin{align*}
 \Pr(Z_a=z)
 &=\frac1{\pi\sqrt a}\int_{-\pi\sqrt a/2}^{\pi\sqrt a/2}
  \cos(u/\sqrt a)^a e^{-\mathrm iuz/\sqrt a}\,du\\
 &=\frac2{\sqrt a}\big(\ph(z/\sqrt a)+o(1)\big).
\end{align*}
The two half-periods in the inversion integral agree since $z\equiv a$
modulo two. On the indicated interval $\cos(u/\sqrt a)^a\le e^{-u^2/2}$
by integrating $\tan v\ge v$ for $0\le v<\pi/2$. Extended by zero,
the cosine power converges in $L^1$ to this Gaussian by dominated
convergence. This makes the Fourier error uniform in $z$. The Gaussian
transform is $\int_{\R} e^{-u^2/2-\mathrm iux}\,du=2\pi\ph(x)$, as
follows by differentiation and integration by parts.

Throughout \eqref{eq:tel}, $a/n=1+O(1/m)$ and
$\abs{2t-a}/\sqrt n$ is bounded. We can therefore replace $\sqrt a$
by $\sqrt n$ at cost $o(k/\sqrt n)$ in the sum. The remaining terms
are a Riemann sum with mesh $1/\sqrt n$ for $\ph$ on a centered interval
of length $s=k/\sqrt n=\sqrt{k/m}$. The floor moves the grid by at most
$2/\sqrt n$, so boundedness of $\ph'$ gives an error $O(s/\sqrt n)$.
Consequently
\[
 D_j(g_*)=H(\sqrt{k/m})+o(\sqrt{k/m}),\qquad
 mD_j(g_*)^2=mH(\sqrt{k/m})^2+o(k).
\]
With \eqref{eq:upper} and Theorem~\ref{thm:expansion}, this proves
Theorem~\ref{thm:main}. \hfill$\square$

\begin{remark}[Dependence on width]\label{rem:width}
The proof also works for $k<m\le\exp(k^{1/321})$. Indeed
$k^{-1/40}\log^8(2n)=o(1)$ since $8/321<1/40$. This controls the
regular-tail error, and $\log^8(2n)/r$ and $\log^2(2n)/k$ also tend
to zero. Every fixed polynomial in $n$ times $q^{-1/2}$ still tends
to zero. These observations cover the width-dependent bounds in
Sections~\ref{sec:variance} and~\ref{sec:opt}.
For arbitrary widths the pair overcount bound $O(m^2p^2)$ need no
longer be $o(kp)$. We make no unrestricted-width asymptotic claim.
\end{remark}

\section{An application to threshold circuits}\label{sec:circuits}

Consider Boolean bottom halfspaces $g_u$ and a Boolean output
\[
 C(B)=\ind\{S(B)\ge\theta\},\qquad
 S=\sum_u c_u g_u,\qquad M_{\rm top}=\sum_u\abs{c_u}.
\]
Use the uniform law on $\cE$ and assume $v=\Var_{\cE} C>0$. Define
\[
 \Delta=\min_{B\in\cE:\,C(B)=1}S(B)
        -\max_{B\in\cE:\,C(B)=0}S(B)>0,\qquad
 V_*=\max_u\Var_W B_{g_u}\le V_{k,m}.
\]
The positive gap is between attained scores. Integer top weights give
$\Delta\ge1$ even if the threshold equals an attained score. We impose
no margin or integrality condition on the bottom gates.

\begin{corollary}[Exact invariance]\label{cor:exact}
If $C(B)=f(\row B)$ on every full-rank input, then
\begin{equation}\label{eq:exact}
 v\Delta\le M_{\rm top}\sqrt{vV_*}.
\end{equation}
For integer top weights this implies
\[
 M_{\rm top}\ge\sqrt{v/V_{k,m}}
 \ge \frac{\sqrt v\,2^{k/2}}{4k(k+1)}
\]
for all $2\le k<m$, and $M_{\rm top}=\Omega(\sqrt{v/k}\,2^{k/2})$
in the range of Theorem~\ref{thm:main}.
\end{corollary}

\begin{proof}
The discriminator argument takes the form
\begin{align*}
 v\Delta
 &\le v\big(\E[S\mid C=1]-\E[S\mid C=0]\big)=\Cov(S,C)\\
 &=\sum_u c_u\Cov_W(B_{g_u},f)
 \le M_{\rm top}\sqrt{vV_*}.
\end{align*}
The equality on the second line uses exact invariance, and the final
step is Cauchy--Schwarz. Now use \eqref{eq:finite} and \eqref{eq:main}.
\end{proof}

In particular this bounds the incoming votes in
$\mathrm{MAJ}\circ\mathrm{THR}$, including $\mathrm{MAJ}\circ\mathrm{MAJ}$,
counting every repeated wire. Signed votes can be
implemented by complementation and a threshold shift. With unrestricted
real top weights the bound constrains $\Delta/M_{\rm top}$, or twice the
normalized margin at the midpoint of the closest opposite scores.
It gives no exponential lower bound on the number of distinct bottom
gates in that model. No deeper circuit bound is asserted.

\subsection{An explicit invariant}

Let $C(B)=\det_{\F} B_{:,1:k}$. Invertible binary left multipliers
have determinant one, so this is a label of the row space. Its density
on $\cE$ is
\begin{equation}\label{eq:det}
 d_{k,m}=
 \frac{\prod_{i=0}^{k-1}(1-2^{i-k})}
      {\prod_{i=0}^{k-1}(1-2^{i-m})}.
\end{equation}
Indeed invertibility of the first block already implies full row rank.
The numerator exceeds $1/4$ since
$\prod_{j=2}^k(1-2^{-j})\ge1-\sum_{j=2}^k2^{-j}>1/2$.
The ratio is largest at $m=k+1$, where it equals
$2^k/(2^{k+1}-1)\le4/7$. Thus the variance stays bounded below.
A circuit for the binary determinant on all square inputs can ignore
the last column at $m=k+1$, giving the same integer top-weight lower
bound $\Omega(2^{k/2}/\sqrt k)$ for that problem.

For completeness, the determinant is computable in parity logspace
by the closed-walk method \citep{MV97}. For the square input $A$, work
modulo $z^{k+1}$ over $\F$. In a trailing principal block of $A$ write
the first row and column separately as
$\left(\begin{smallmatrix}a&r\\ c&D\end{smallmatrix}\right)$.
Clearing the first row of the corresponding block of $I+zA$ against
$I+zD$ gives the ratio of their determinants as
\[
 1+za+z^2 r(I+zD)^{-1}c
 =1+za+\sum_{\ell=0}^{k-2}z^{\ell+2}rD^\ell c .
\]
These ratios telescope to $\det(I+zA)$, whose degree-$k$ coefficient
is $\det A$. At each position choose degree zero or one walk returning
to that position, with all internal vertices strictly later and all
traversed entries one. Accept exactly when the total length is $k$.
Fixed-length binary guesses of lengths and vertices with out-of-range
rejection give one branch per choice. Counters, current vertex and input
addresses use $O(\log k)$ space. The parity of accepting branches is
the required coefficient. This example uses no reduction that changes
circuit depth or input length beyond the extra ignored column.

\subsection{What survives without exact invariance}

For independent uniform $B\in\cE$ and $A\in\GL_k(\F)$ let
$\eps_{\rm inv}=\Pr(C(AB)\ne C(B))$. Conditional on $W$, the two bases
are independent and uniform. Thus
\[
 a=\eps_{\rm inv}/2=\E[B_C(1-B_C)],\qquad \Var_W B_C=v-a.
\]
In particular a single halfspace satisfies
$\eps_{\rm inv}\ge2(v-V_{k,m})$. For a threshold of halfspaces we have
\begin{equation}\label{eq:noisy}
 v\Delta\le M_{\rm top}\big(\sqrt{(v-a)V_*}+a\big).
\end{equation}
Indeed, in the total covariance formula for each $g_u$ and $C$, the
between-space contribution is at most $\sqrt{(v-a)V_*}$ in modulus.
Within one space the covariance is the product of $B_C(1-B_C)$ and
a difference of conditional means of $g_u$, hence at most $B_C(1-B_C)$
in modulus, with zero covariance on a constant orbit. Sum with weights
and use the first line of the proof of Corollary~\ref{cor:exact}.

If $C$ disagrees with an invariant target with probability $\xi$, then
$\eps_{\rm inv}\le2\xi$ and their means differ by at most $\xi$.
If instead each elementary row addition has disagreement at most
$\xi$, elimination uses at most $k(k-1)$ additions and $k$ swaps of
three additions each. Each intermediate matrix remains uniform, giving
$\eps_{\rm inv}\le(k^2+2k)\xi$. At constant balance \eqref{eq:noisy}
still gives exponential integer weight for exponentially small error,
but the additive $a$ prevents that conclusion for general
inverse-polynomial error.

The following localized form can be useful when many orbits have
mixed outputs. It needs only two collections of spaces whose bases
usually receive opposite answers.

\begin{proposition}\label{prop:pure}
For any nonempty sets $A_1,A_0\subseteq\Gr(k,m)$ put
$\alpha_b=\Pr(W\in A_b)$,
$\eta_1=\E[1-B_C\mid W\in A_1]$ and
$\eta_0=\E[B_C\mid W\in A_0]$. Then
\begin{equation}\label{eq:pure}
 \Delta\le M_{\rm top}\left(
 \sqrt{(\alpha_1^{-1}+\alpha_0^{-1})V_*}+\eta_1+\eta_0\right).
\end{equation}
\end{proposition}

\begin{proof}
If either error is one, use $\Delta\le M_{\rm top}$. Otherwise condition
on $W\in A_b$ and then on $C=b$. These two resulting distributions are
supported on opposite outputs, so their expected scores differ by at
least $\Delta$. The second conditioning changes each bottom mean by
at most $\eta_b$ since $0\le g_u\le1$. Before this conditioning the
difference of the two means is the inner product of $B_{g_u}$ with
$\psi=\ind_{A_1}/\alpha_1-\ind_{A_0}/\alpha_0$. This function has mean
zero and squared norm
$\alpha_1^{-1}+\alpha_0^{-1}-2\Pr(A_1\cap A_0)/(\alpha_1\alpha_0)$.
Cauchy--Schwarz and summation give \eqref{eq:pure}, even if the sets
overlap.
\end{proof}

Taking the two exact label classes recovers \eqref{eq:exact}, since
$\alpha_1^{-1}+\alpha_0^{-1}=1/v$. If each class has a set of pure
orbits of density at least $1/4$, integer weights require
$M_{\rm top}\ge1/\sqrt{8V_{k,m}}$ regardless of the remaining outputs.
More generally, densities at least $2^{-o(k)}$ and
$\eta_1+\eta_0=o(1/M_{\rm top})$ force $M_{\rm top}=2^{\Omega(k)}$
by \eqref{eq:finite}.

\subsection{Why the support condition matters}

A large difference of output means alone cannot replace opposite
supports. For the test of weight at least 11 on 20 bits, mix the uniform
weight-11 layer with the all-zero string in proportions $10/11$ and
$1/11$. Compare this with the uniform weight-10 layer. All bit means
are $1/2$ in both laws, yet the output means differ by $10/11$.
Weighting spaces by the positive and negative parts of $B_C-\E C$
can likewise retain both output values within a single distribution.

Here is a counterexample on the actual basis orbits for all $2\le k<m$.
Compare rows one and two as binary integers, once with the first bit
most significant and once with the last bit most significant. Let
$g_1,g_2$ indicate that row one is smaller in the respective orders,
and set $C=g_1\land g_2$. Each comparison is a halfspace. Swapping the
distinct rows complements both tests, so $B_{g_1}=B_{g_2}=1/2$ on
every space. Nevertheless $\Var_W B_C>0$.

To see the strict inequality, the first two rows are uniform distinct
nonzero points of $W$. Their difference $d$ is uniform nonzero, and
given $d$ the first row is uniform on $W\setminus\{0,d\}$.
Both tests accept exactly when that row vanishes at the first and last
nonzero positions of $d$. The two coordinate functionals restricted
to $W$ are nonzero. If equal they give $2^{k-1}-1$ accepting choices,
and if independent they give $2^{k-2}-1$. On
$W_0=\langle e_1,\ldots,e_k\rangle$ these functionals agree for exactly
$k$ differences. On $W_1=\langle e_1+e_m,e_2,\ldots,e_k\rangle$ they
agree for all $2^{k-1}$ differences with first bit one and for the
$k-1$ remaining unit differences. Thus $B_C(W_1)>B_C(W_0)$.
In particular the bound
$\Var_W B_C\le M_{\rm top}\sqrt{V_*}/2$ fails without invariance.

For arbitrary Boolean bottom functions the obstruction can even be of
constant size. Keep $g_1$ and use a second function equal to $g_1$ when
an invariant label $f(W)$ is one and to $1-g_1$ otherwise. Both orbit
means are constant and their conjunction has orbit mean $f(W)/2$.
This second function need not be a halfspace. Taking the two label
classes gives equality in \eqref{eq:pure} with $V_*=0$,
$\eta_1=1/2$, $\eta_0=0$, $M_{\rm top}=2$ and $\Delta=1$.
Thus control of the separate variances alone loses information about
dependence within an orbit.

\appendix
\section{Finite examples and verification}\label{sec:finite}

The analytic theorems above are independent of computation.
The accompanying \texttt{Scripts/check.py} uses integer and rational
arithmetic. We describe the calculations so that the finite claims
can be checked independently.

\subsection{Counting ordered bases}

For any real table, Walsh orthogonality and inversion on subspaces give
\begin{equation}\label{eq:mobius}
 \begin{aligned}
 I_g(W)&=\sum_{v_1,\ldots,v_k\in W^\perp}\widehat g(v_1,\ldots,v_k),\\
 b_k B_g(W)&=\sum_{U\le W}(-1)^c2^{\binom c2}\abs U^k I_g(U),
                  \qquad c=k-\dim U .
 \end{aligned}
\end{equation}
The matrix Walsh coefficients are normalized by $2^{-km}$. In the
second identity, a tuple spanning $T\le W$ has coefficient
$\sum_{T\le U\le W}(-1)^c2^{\binom c2}$, which equals
$\prod_{i=0}^{d-1}(1-2^i)=\ind\{d=0\}$ for $d=k-\dim T$.
Indeed the coefficient of $z^c$ in $\prod_{i=0}^{d-1}(1+2^i z)$ is
$2^{\binom c2}$ times the number of codimension-$c$ subspaces in
dimension $d$. This follows by induction, counting $c$-spaces by
duality and splitting according to containment in a fixed hyperplane.
Each $(c-1)$-space of that hyperplane has $2^{d-c}$ extensions outside it.

Only the first line of \eqref{eq:mobius} restricts frequency rank to
$m-k$. For example, on the space spanned by the first $k$ coordinate
vectors the character $(-1)^{X_{11}+X_{22}}$ has independent-row mean
zero and basis mean $2/((q-1)(q-2))$. Summing over distinct nonzero
first and second rows gives numerator $(-1)(-1)-(-1)=2$.
The basis means are $1/3$ at $k=2$ and $1/21$ at $k=3$.

There is also a finite search over real halfspaces. Write $x_R=(1,R)$
with the entries flattened and $G=\abs{\Gr(k,m)}$. For each invertible
matrix $Y$ of $n+1$ feature rows from the cube and each vector
$s\in\{-1,1\}^{n+1}$, count
\[
 c_W=\#\{R:\row R=W,\;(\det Y)x_R\operatorname{adj}(Y)s>0\}.
\]
Then $V_{k,m}$ is the maximum of
$\big(G\sum_W c_W^2-(\sum_W c_W)^2\big)/(Gb_k)^2$ over these choices.
Each candidate is a halfspace, and the tight-row argument in
Lemma~\ref{lem:sandwich} includes every realizable table.
The factor $(\det Y)^2>0$ preserves the sign of $x_RY^{-1}s$.
Here the determinants use ordinary integer arithmetic.

\subsection{Small dimensions}

\begin{table}[ht]
\centering
\caption{Exact indicator variances. We maximize over cutoffs for equal
weights. Only the first witness is certified globally optimal.}
\label{tab:small}
\begin{tabular}{@{}ccccc@{}}
\toprule
$(k,m)$ & Best equal-weight cut & Equal weights & Zero-column test & Witness\\
\midrule
$(2,3)$ & $\le 3$ & $22/147$ & $6/49$ & $157/882$\\
$(2,4)$ & $\le 3$ & $94/735$ & $4/25$ & $652/3675$\\
$(3,4)$ & $\le 5$ & $5263/88200$ & $14/225$ & $103/1575$\\
\bottomrule
\end{tabular}
\end{table}

In order from top to bottom in Table~\ref{tab:small}, the witnesses are
lower cuts $\ip{w}{X}\le t$ with
\[
 \left(\begin{pmatrix}-5&-3&-4\\-3&-5&-4\end{pmatrix},-14\right),
 \quad
 \left(\begin{pmatrix}1&0&-5&-15\\0&-3&-10&-15\end{pmatrix},-19\right),
 \quad
 \left(\begin{pmatrix}-5&0&0&-13\\-3&0&0&-1\\-6&0&0&-13\end{pmatrix},-15\right).
\]

For $(2,3)$ the first witness gives sorted counts $(0,0,0,4,5,5,6)$.
Here is a smaller exhaustive upper certificate for this case. Encode the
six input bits by complementing individual bits and permuting positions
so that the weights are nonnegative and nondecreasing from least to
most significant. If the lower cut accepts more than 32 cube points,
complement its output and reverse every encoded bit. This gives a
lower cut for the same ordered weights, of size at most 32. Output
complementation preserves the objective. All input complement masks
are enumerated, since they need not preserve rank.

A lower cut containing $x$ must contain $y$ whenever each suffix of $y$
has at most as many ones as the corresponding suffix of $x$. This
follows by expressing the score using successive differences of the
sorted weights times suffix counts. Increasing binary integer order
is a linear extension, since at the highest differing bit $y$ must
have zero. Recursively omit or include the next word, allowing inclusion
only after its predecessors and enforcing the size cap. This yields 607
ideals, a cover that need not consist solely of halfspaces.

Row and column permutations preserve variance. They put a largest
weight in the first cell and order the two remaining cells of the first
row. For each of $5!/2$ assignments and $2^6$ masks, encode the six
bases of each of the seven spaces and intersect with each ideal.
Among $2{,}330{,}880$ cases the largest numerator
$7\sum c_W^2-(\sum c_W)^2$ is $314$. The witness attains it, giving
$V_{2,3}=314/42^2=157/882$. No exhaustive optimality assertion is made
for either four-column example.

\subsection{A finite check at dimension 64}

For the symmetric gate $g_*$ put $N_0=\sum_j\ind_{Z_j}$. Since
$p_2\le p^2$, $\Var N_0\le mp$. By symmetry,
\[
 \Cov(B_{g_*},N_0)=mp\big(\E[B_{g_*}\mid Z_1]-\E B_{g_*}\big).
\]
The interval expansion in Lemma~\ref{lem:sandwich} permits cost
$L=3+\operatorname{bitlength}(km+1)$ using the count modulo $2km+1$.
Apply \eqref{eq:transfer} in dimensions $m-1$ and $m$ to the two
means, respectively. Their errors sum to at most
$(256+128)k^2 L\,2^{-m}$. Cauchy--Schwarz therefore gives
\begin{equation}\label{eq:finite-lb}
 \Var B_{g_*}\ge mp\left(D_1(g_*)-384k^2L\,2^{-m}\right)_+^2 .
\end{equation}
For $k=64$ and $m=65,70,128$, exact binomial arithmetic in
\eqref{eq:tel} gives a parenthesis greater than $1/4$, and the lower
bound exceeds $2^{-63}$ in each case. The uniform upper bound
\eqref{eq:finite} is below $2^{-35}$. These inequalities test the
finite bounds, without asserting a convergence rate for the maximum.

The script separately checks the normal approximation to the
\emph{column effect}. It encloses $D_1(g_*)^2/H(\sqrt{k/m})^2$ using
alternating-series bounds, including a wide example $m=k^2$.
For $s=\sqrt{k/m}$ the identity used is
\[
 H(s)=\frac{s}{\sqrt{2\pi}}\sum_{\ell\ge0}
                \frac{(-s^2/8)^\ell}{(2\ell+1)\ell!}.
\]
Squaring permits rational bounds since $s^2=k/m$. The script brackets
the series between its 13- and 14-term partial sums. It encloses $\pi$
using the same alternating-series rule in Machin's identity
$\pi=16\arctan(1/5)-4\arctan(1/239)$. Table~\ref{tab:ratios} reports
the resulting enclosures.

\begin{table}[ht]
\centering
\caption{Rational bounds on $10^6 D_1(g_*)^2/H(\sqrt{k/m})^2$ at $k=64$.
The ratio concerns a single column under independent fair bits.}
\label{tab:ratios}
\begin{tabular}{@{}r@{\hspace{2em}}rrrr@{}}
\toprule
$m$ & $65$ & $70$ & $128$ & $4096$\\
\midrule
Lower & $1\,007\,086$ & $1\,006\,617$ & $1\,003\,738$ & $1\,000\,121$\\
Upper & $1\,007\,087$ & $1\,006\,618$ & $1\,003\,739$ & $1\,000\,122$\\
\bottomrule
\end{tabular}
\end{table}

\newpage
\subsection{Checks on the circuit assumptions}

For the first $2\times2$ block let $u$ and $w$ count the diagonal
and off-diagonal ones. The halfspaces $\ind\{2u-w\ge3\}$ and
$\ind\{2w-u\ge3\}$ test which of the two products in the determinant
is uniquely one. Their sum equals the binary determinant. On
$\Gr(2,3)$ the determinant has density $4/7$, variance $12/49$, and
each bottom gate has variance of its orbit mean $3/49$ by row swapping.
Thus \eqref{eq:exact} is tight with $M_{\rm top}=2$ and $\Delta=1$.
Allowing one additional rejecting basis to be accepted by a point
indicator gives $a=5/252$ in \eqref{eq:noisy}. For the two opposite
orders of Section~\ref{sec:circuits} the variance of the conjunction's
orbit mean is $17/882$, $607/22050$, and $8/1575$ in the order of
Table~\ref{tab:small}.

\subsection{Dependence on the group and the test}

The last row is fixed under the upper unitriangular group. Its
first entry has projected variance $(1-(2^m-1)^{-2})/4$ for that
group. Under the full group this is multiplied by the factor in
\eqref{eq:sample} with $d=k$. The two values at $(3,4)$ are $56/225$
and $32/1575$. Even for this smaller group, variance $1/4$ is impossible
on $\cE$. The action is free with $2^{k(k-1)/2}$ elements, so the
number of orbits is $\prod_{i=0}^{k-1}(2^{m-i}-1)$, which is odd.
Equality would require half the orbit means to be zero and half one.

For the full group, independent fair labels on all full-rank
matrices give independent orbit means of variance $1/(4b_k)$, hence
expected variance across spaces $(1-1/G)/(4b_k)$. Only a fraction
$2^{-G(b_k-1)}$ of the tables are invariant.

An arbitrary lookup can compute the determinant itself.
On $2\times3$ inputs with rows chosen from $\{1,2\}$ and $\{5,6\}$,
respectively, reading the first column as the low bit gives the table
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$,
which precludes nested accepting sections. For a Boolean lookup on
at most $b$ individual bits one can still bound orbit variance by
$2^b/(q-1)$. On the full cube each nonconstant Walsh character
averages under left multiplication to an equal average of at least
$q-1$ orthogonal characters, by transitivity on a nonzero frequency
column. Its averaged norm is at most $1/\sqrt{q-1}$. The sum of absolute
nonconstant coefficients is at most $2^{b/2}/2$ by Parseval and the
Boolean variance bound. Restriction to $\cE$ costs at most a factor
four in squared norm since its density exceeds $1/4$. Centering on
$\cE$ can only decrease the squared distance to the original mean.
This observation concerns a single lookup.

\paragraph{Reproducibility and formal verification.}
The proofs and accompanying Lean~4.36.0 formalization were prepared with
AI assistance under human direction. The standalone companion Lean~4.36.0
and Mathlib~v4.36.0 library (87 modules, 746 theorems and lemmas, built
with \texttt{warningAsError} and verified with
\texttt{leanchecker -{}-fresh}) formally proves all ten named results in
this paper: Theorems~\ref{thm:main} and~\ref{thm:expansion},
Propositions~\ref{prop:frames} and~\ref{prop:pure},
Lemmas~\ref{lem:condition}, \ref{lem:sandwich}, \ref{lem:remainder},
\ref{lem:blocks}, and~\ref{lem:columns}, and Corollary~\ref{cor:exact},
together with the finite tables and the exhaustive global optimum
$V_{2,3}=157/882$ over all real weights and cutoffs. Every declaration
uses zero \texttt{sorry}, \texttt{admit}, custom axioms, or
\texttt{native\_decide}, depending only on subsets of the standard Lean
axioms (\texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}). Ancillary prose remarks and independent finite
checks are verified in Python using only the standard library: run
\texttt{python3 -B Scripts/check.py} with Python 3.10 or later.
The public repository includes the manuscript source, overview, Lean~4
package, and Python checks.
\par\smallskip\noindent
{\small\urlstyle{same}\url{https://github.com/Zollicoff/public-cs-math-results/tree/main/Halfspace_Grassmannian_OrbitVariance}\par}

\clearpage
\renewcommand{\bibfont}{\small\raggedright}
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}